\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage{booktabs,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}_3}
\newcommand{\blank}{\ast}
\title[Three dominating sets at girth 336]{Cubic bipartite graphs of girth at least 336 split into three dominating sets}
\author{Vamshi Jandhyala}
\address{London, United Kingdom. ORCID 0009-0006-6708-5805}
\date{Preprint v1, 21 December 2026; not peer reviewed.}
\begin{document}
\begin{abstract}
Kostochka asked whether the vertex set of every cubic bipartite graph can be partitioned into three dominating
sets, and Henning posed this as a conjecture. We prove it for cubic bipartite graphs of girth at least $336$, and
more generally show that every cubic graph with a perfect matching and girth at least $337$ has such a partition.
The colouring runs a periodic pattern $0,1,2,0,1,2,\dots$ along the cycles of the $2$-factor left by the matching,
and repairs the pattern inside short windows, one per slot of length about $3\cdot 84$, using the colours offered
by the matching partners of the window. Each slot chooses at random between two disjoint candidate windows, the
unchosen one supplying offers to other windows. The failure probability of a window is computed exactly by a
dynamic programme over sets of colour pairs, and the Lov\'asz local lemma finishes the proof. The whole argument,
including the exact computation, is formalised in Lean.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A set of vertices dominates a graph if every vertex is in the set or adjacent to it. In a cubic graph every
closed neighbourhood $N[v]$ has four vertices, so at most four disjoint dominating sets can exist, and the
question of interest is whether three always can. They cannot in general: Henning gives two cubic graphs on eight
vertices whose vertex sets do not split into three dominating sets \cite[Fig.~15.1]{Henning}. For bipartite graphs
Kostochka asked whether they always can, and Henning posed this as a conjecture
\cite[Conjecture~4]{Henning}.

\begin{quote}
\emph{Conjecture} (Kostochka; Henning \cite{Henning}). The vertex set of every cubic bipartite graph can be
partitioned into three dominating sets.
\end{quote}

Equivalently, there is a map $\varphi\colon V\to\Z$ such that every closed neighbourhood $N[v]$ sees all three
colours; each colour class is then a dominating set. We call such a $\varphi$ \emph{domatic}. The conjecture would
imply that a cubic bipartite graph of order $n$ has domination number at most $n/3$, a question of Kostochka and
Stodolsky that Henning also poses as a conjecture \cite[Conjecture~3]{Henning}. Calkin and Dankelmann proved that a random cubic graph has a domatic colouring
asymptotically almost surely \cite{CD}; Collins, Hook, McBee and Trenk study the same property for general graphs
as the closed $3$-balance number $\beta_3[G]\le 1$ \cite{CHMT}. Hao, Liu and Romaniello show that every
$3$-connected det-extremal cubic bipartite graph has a fall $3$-colouring, a proper colouring in which every closed
neighbourhood sees all three colours, which settles the conjecture for that class \cite[Corollary~1.2]{HLR}.

The natural first attempt explains both the method and its difficulty. Take a perfect matching $M$ (a cubic
bipartite graph has one, by K\H{o}nig's theorem \cite{Konig}). Removing it leaves disjoint cycles, and along a
cycle of length divisible by three the pattern $0,1,2,0,1,2,\dots$ gives every vertex all three colours from
itself and its two cycle neighbours. On a cycle of length $L\equiv 1\pmod 3$ the pattern breaks at one seam: going
round once, the colours read $0,1,2,\dots,0,1,2,0$, and the last vertex and the first both carry $0$. Calkin and
Dankelmann repair such a seam with the colours of the matching partners \cite{CD}. In a general graph the partners
of a repair site are tangled with other repair sites, and the difficulty is to keep the repairs from interfering.
Large girth spreads the partners out.

\begin{theorem}\label{thm:main}
Every finite cubic graph with a perfect matching and girth at least $337$ has a domatic colouring. Every finite
cubic bipartite graph of girth at least $336$ has a domatic colouring, so its vertex set splits into three
dominating sets.
\end{theorem}

The proof (Sections~\ref{sec:model}--\ref{sec:lll}) is probabilistic. Cut every cycle into slots of length
between $2w$ and $3w$, with $w=84$. Give each slot a random phase, colour periodically, and in each slot let a
window of $w$ consecutive vertices deviate from the pattern so that the phases of neighbouring slots fit together.
A window can be filled in if the matching partners of its vertices supply the right colours. The two new ideas,
both due to Codex (see the declaration at the end), are that each slot chooses between two disjoint candidate
windows at random, so that the vertices of the unchosen candidate are free to help other windows, and that the
probability that a window cannot be filled in is computed exactly rather than bounded. The girth condition makes
the partners of one window lie in distinct slots, so their help is independent, and the Lov\'asz local lemma
\cite{EL} shows that with positive probability every window can be filled in. Section~\ref{sec:lean} describes the
Lean formalisation, which checks every step including the exact computation.

\section{The cycle model and the girth}\label{sec:model}

Let $G$ be cubic with a perfect matching $M$. Every vertex has two edges outside $M$, so $G-M$ is a disjoint union
of cycles. Orient each cycle and write $\sigma(v)$ for the successor of $v$ and $m(v)$ for its partner in $M$. Then
\[
N[v]=\{v,\ \sigma(v),\ \sigma^{-1}(v),\ m(v)\},
\]
so $\varphi$ is domatic exactly when, for every $v$, the four colours $\varphi(v)$, $\varphi(\sigma v)$,
$\varphi(\sigma^{-1}v)$, $\varphi(m v)$ include all of $\Z$. Large girth enters only through the following three
separation facts.

\begin{lemma}\label{lem:far}
Suppose $G$ has girth at least $K$. Then
\begin{enumerate}
\item every cycle of $G-M$ has length at least $K$;
\item $m(v)\ne\sigma^j(v)$ whenever $|j|+1<K$;
\item $m(\sigma^i v)\ne\sigma^j(m v)$ whenever $(i,j)\ne(0,0)$ and $|i|+|j|+2<K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) holds because a cycle of $G-M$ is a cycle of $G$. For (2), $m(v)\ne v$, and $m(v)\ne\sigma^{\pm1}(v)$ because $G$ is simple and the edge
$v\sigma(v)$ is not in $M$; for $2\le|j|$ the path of $|j|$ cycle edges from $v$ to $\sigma^j(v)$ and the edge
$v\,m(v)$ would form a cycle of length $|j|+1<K$. For (3), the $|i|$ cycle edges from $v$ to $\sigma^i v$, the
matching edge at $\sigma^i v$, the $|j|$ cycle edges from $\sigma^j(m v)$ back to $m(v)$ and the matching edge at
$v$ form a closed walk of length $|i|+|j|+2$. The two matching edges are distinct: otherwise either $\sigma^i v=v$ and $\sigma^j(m v)=m(v)$, so
$i=j=0$ by (1), or $\sigma^i v=m(v)$, excluded by (2). So the walk uses the edge $v\,m(v)$ exactly once, and a
closed walk using an edge exactly once contains a cycle through that edge of at most the walk's length.
\end{proof}

\section{Slots, phases and windows}\label{sec:slots}

From now on $w=84$ and every cycle of $G-M$ has length at least $4w=336$.

\subsection*{Slots} On a cycle of length $L$ fix a starting vertex and number the vertices $0,\dots,L-1$ along
$\sigma$. Put $q=\lfloor L/2w\rfloor\ge2$. The first $q-2$ slots are consecutive blocks of exactly $2w$ vertices, and
the remaining $R=L-2w(q-2)$ vertices, with $4w\le R<6w$, form two slots of $\lfloor R/2\rfloor$ and $\lceil R/2\rceil$
vertices. Every slot length $\ell$ therefore satisfies
\begin{equation}\label{eq:slotlen}
2w\le \ell\le 3w=252,\qquad\text{and}\qquad \ell\le 3w-1=251\ \text{ if $L$ is even},
\end{equation}
since for even $L$ the remainder $R$ is even and at most $6w-2$. We fix $B=252$, or $B=251$ when every cycle has
even length. The slots of a cycle are cyclically ordered; $\mathrm{next}(s)$ is the slot after $s$. A vertex $u$ has
a slot $\mathrm{slot}(u)$ and a position $\mathrm{pos}(u)$ in it, counted from $0$.

\subsection*{Halves and phases} Write $\mu_s=\lfloor\ell_s/2\rfloor$. The \emph{left half} of slot $s$ is the
positions below $\mu_s$, the \emph{right half} the rest. Each slot $s$ receives a phase $\theta_s\in\Z$, which is
the colour of its first vertex in the periodic rule anchored at the start of $s$. A vertex in the left half of $s$
follows the rule anchored at $s$; a vertex in the right half follows the rule anchored at the next slot. In formulas,
\begin{equation}\label{eq:rho}
\rho(u)=\begin{cases}\theta_s+\mathrm{pos}(u) & \text{$u$ in the left half of $s$},\\
\theta_{\mathrm{next}(s)}+\mathrm{pos}(u)-\ell_s & \text{$u$ in the right half of $s$}.\end{cases}
\end{equation}
Read in words: $\rho$ counts up by one per step along the cycle, restarting from $\theta_t$ at the start of each slot
$t$ and running backwards from that start through the right half of the previous slot. We write $\iota(u)$ for the
slot whose phase $\rho(u)$ uses. The vertices with $\iota(u)=t$ form the \emph{block} of $t$: the right half of the
slot before $t$ and the left half of $t$. A block has $\lceil\ell'/2\rceil+\lfloor\ell/2\rfloor\le B$ vertices, and
any two vertices of one slot, or of one block, are $\sigma^j$ of each other for some $|j|\le B-1$.

The rule $\rho$ is consistent inside each half but jumps by $\theta_{\mathrm{next}(s)}-\theta_s-\ell_s$ at the middle
of slot $s$. That jump is where the window goes.

\subsection*{Candidate windows} Slot $s$ has two \emph{candidate windows} of $w$ vertices each: the left candidate,
positions $\mu_s-w,\dots,\mu_s-1$ (the end of the left half), and the right candidate, positions
$\mu_s,\dots,\mu_s+w-1$ (the start of the right half). Both fit inside the slot because $\ell_s\ge2w$. A fair coin,
independent for each slot, \emph{selects} one of them; let $a_s$ be the first position of the selected window.

\subsection*{The colouring} Outside the selected windows set $\varphi(u)=\rho(u)$. Before the selected window of $s$
this is the rule anchored at $s$, after it the rule anchored at $\mathrm{next}(s)$, because the selected window
always contains the middle of the slot or touches it. The $w$ vertices $u_0,\dots,u_{w-1}$ of the selected window
(position $a_s+i$ for $u_i$) receive colours $x_1,\dots,x_w$ to be chosen, and we prescribe two colours on each
side:
\begin{equation}\label{eq:ends}
\begin{aligned}
x_0&=\theta_s+a_s-1, & x_1&=\theta_s+a_s,\\
x_w&=\theta_{\mathrm{next}(s)}+a_s+w-1-\ell_s,\qquad & x_{w+1}&=\theta_{\mathrm{next}(s)}+a_s+w-\ell_s.
\end{aligned}
\end{equation}
In words, the window must start the way the left rule would and end the way the right rule would; $x_0$ and
$x_{w+1}$ are the colours that the vertices just outside the window receive in any case.

\begin{lemma}\label{lem:colour}
Suppose that for every slot $s$ the colours $x_0,\dots,x_{w+1}$ satisfy \eqref{eq:ends} and, for each $i<w$,
\begin{equation}\label{eq:cover}
\{x_i,\ x_{i+1},\ x_{i+2},\ \varphi(m(u_i))\}=\Z .
\end{equation}
Then $\varphi$ is domatic.
\end{lemma}

\begin{proof}
Every vertex $v$ outside the selected windows, together with $\sigma^{-1}v$ and $\sigma v$, carries three
consecutive values of one periodic rule, hence all of $\Z$. This holds inside a half; across the start of a slot
$t$, where both sides use the rule anchored at $t$; and next to a window, by \eqref{eq:ends}. Where two selected
windows meet at a slot boundary, the prescriptions of both windows at the two vertices straddling the boundary are
the values of the rule anchored there, so they agree. For a window vertex $u_i$, the colours of
$\sigma^{-1}u_i,u_i,\sigma u_i$ are $x_i,x_{i+1},x_{i+2}$, and \eqref{eq:cover} adds the colour of its partner.
\end{proof}

\subsection*{Offers} Condition \eqref{eq:cover} involves $\varphi(m(u_i))$, which may itself be a window colour
still to be chosen. To decouple the windows we only use partners whose colour is already fixed. A vertex $u$
\emph{offers} its colour $\rho(u)$ if it lies in the candidate window of its slot that was not selected, or if it lies
in neither candidate and an independent fair private coin for $u$ says so. Otherwise it offers the blank $\blank$.
A vertex of a selected window never offers, so an offering vertex lies outside every selected window and its final
colour is the colour it offers. It follows that \eqref{eq:cover} holds as soon as
\begin{equation}\label{eq:window}
\{x_i,\ x_{i+1},\ x_{i+2}\}\cup\{h_i\}\supseteq\Z\quad\text{for all }i<w,
\end{equation}
where $h_i$ is the offer of $m(u_i)$ and a blank contributes nothing.

Figure~\ref{fig:slot} shows one slot. The private coins look wasteful but make every vertex offer with probability
exactly $1/2$, which is what makes the offers of one window identically distributed.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.47cm,y=0.55cm]
\draw[thick,fill=gray!25,rounded corners=2pt] (6.6,-0.4) rectangle (11.4,0.4);
\draw[thick,rounded corners=2pt] (11.6,-0.4) rectangle (16.4,0.4);
\draw (-0.5,0) -- (23.5,0);
\foreach \i in {0,...,23} { \fill (\i,0) circle (1.6pt); }
\node[above] at (9,0.45) {\small selected};
\node[above] at (14,0.45) {\small not selected};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,1.6) -- (11.4,1.6) node[midway,above=4pt]{\small left half: $\theta_s+\mathrm{pos}$};
\draw[decorate,decoration={brace,amplitude=4pt}] (11.6,1.6) -- (23,1.6) node[midway,above=4pt]{\small right half: $\theta_{\mathrm{next}(s)}+\mathrm{pos}-\ell_s$};
\draw[dashed] (11.5,-0.6) -- (11.5,1.5);
\foreach \i/\x in {7/3.0,8/4.2,10/5.4} { \draw[-{Stealth}] (\i,-0.45) -- (\x,-2.9); }
\node[below,align=center] at (4.2,-3.0) {\small partners in other slots:\\ \small free colours $x_1,\dots,x_w$ look here};
\foreach \i/\x in {13/18.6,15/19.8} { \draw[-{Stealth},gray] (\i,-0.45) -- (\x,-2.9); }
\node[below,align=center] at (19.2,-3.0) {\small periodic colours $\rho(u)$\\ \small offered to other windows};
\end{tikzpicture}
\caption{One slot. The coin selected the left candidate (shaded). Its $w$ vertices are recoloured, and each
looks to its matching partner, which lies in another slot by Lemma~\ref{lem:sep}, for a missing colour. The
vertices of the unselected right candidate keep the periodic colour and offer it to the windows of other slots.}
\label{fig:slot}
\end{figure}

\section{The window problem and its exact failure probability}\label{sec:window}

A selected window can be completed if some sequence satisfies \eqref{eq:ends} and \eqref{eq:window}. Whether it can
depends only on three things: the start colour $\alpha=x_0$ (then $x_1=\alpha+1$), the end colour $\beta=x_w$ (then
$x_{w+1}=\beta+1$), and the offer word $h=(h_0,\dots,h_{w-1})\in(\Z\cup\{\blank\})^w$. It is decided by scanning
the window once, carrying the set of colour pairs $(x_i,x_{i+1})$ that are reachable while respecting \eqref{eq:window}
at all earlier positions.

\begin{lemma}[reachable pairs]\label{lem:dp}
Let $S_0=\{(\alpha,\alpha+1)\}$ and
\[
S_{i+1}=\bigl\{(b,c)\ :\ (a,b)\in S_i,\ c\in\Z,\ \{a,b,c\}\cup\{h_i\}\supseteq\Z\bigr\}.
\]
The window can be completed exactly when $(\beta,\beta+1)\in S_w$.
\end{lemma}

\begin{proof}
By induction on $i$, $S_i$ is the set of pairs $(x_i,x_{i+1})$ over all sequences $x_0,\dots,x_{i+1}$ that start with
$(\alpha,\alpha+1)$ and satisfy \eqref{eq:window} at positions below $i$.
\end{proof}

In words: a state is a set of at most nine ordered pairs, so there are at most $512$ states, and the condition at a
window vertex asks the three consecutive window colours, with the partner's offer, to cover $\Z$.

Fix a slot $s$ and one of its candidates, and call the candidate \emph{bad} if the coin of $s$ selects it and it
cannot be completed. Let $A_{s,0}$ and $A_{s,1}$ be the events that the left or right candidate of $s$ is bad. If none
of these events occurs, every selected window can be completed and Lemma~\ref{lem:colour} gives a domatic colouring.

\begin{lemma}[separation]\label{lem:sep}
Suppose the girth is at least $w+B+1$, and let $u_0,\dots,u_{w-1}$ be a candidate window of slot $s$ with partners
$v_i=m(u_i)$. Then $\mathrm{slot}(v_i)\ne s$ and $\iota(v_i)\notin\{s,\mathrm{next}(s)\}$ for every $i$, and for
$i\ne j$ both $\mathrm{slot}(v_i)\ne\mathrm{slot}(v_j)$ and $\iota(v_i)\ne\iota(v_j)$.
\end{lemma}

\begin{proof}
If $\mathrm{slot}(v_i)=s$ then $v_i=\sigma^j(u_i)$ with $|j|\le B-1$, against Lemma~\ref{lem:far}(2). If
$\iota(v_i)=s$, then $v_i$ lies between position $\mu_{s'}$ of the previous slot $s'$ and position $\mu_s-1$ of $s$,
while $u_i$ lies between positions $\mu_s-w$ and $\mu_s+w-1$; so $v_i=\sigma^j(u_i)$ with
$|j|\le\lceil\ell_{s'}/2\rceil+\lfloor\ell_s/2\rfloor+w-1\le B+w-1$, using the block bound, again against
Lemma~\ref{lem:far}(2); the case $\iota(v_i)=\mathrm{next}(s)$ is symmetric. If $\mathrm{slot}(v_i)=\mathrm{slot}(v_j)$ or $\iota(v_i)=\iota(v_j)$ for $i\ne j$, then
$v_j=\sigma^k(v_i)$ with $|k|\le B-1$ and $u_j=\sigma^{j-i}(u_i)$ with $1\le|j-i|\le w-1$, so
$m(\sigma^{j-i}u_i)=\sigma^k(m u_i)$ with $|j-i|+|k|+2\le w+B$, against Lemma~\ref{lem:far}(3).
\end{proof}

\begin{lemma}[offer law]\label{lem:law}
Conditional on the coin of $s$ and the phases $\theta_s$, $\theta_{\mathrm{next}(s)}$, the offers $h_0,\dots,h_{w-1}$
read by a candidate window of $s$ are independent, each blank with probability $1/2$ and each colour with probability
$1/6$.
\end{lemma}

\begin{proof}
The offer of $v_i$ is a function of two independent random choices: the coin deciding whether $v_i$ offers (the coin
of its slot if $v_i$ lies in a candidate, its private coin otherwise; either way it offers with probability $1/2$)
and the phase $\theta_{\iota(v_i)}$, which makes $\rho(v_i)$ uniform on $\Z$. By Lemma~\ref{lem:sep} these choices are
distinct for distinct $i$ (two candidates in different slots use different coins, and a private coin belongs to one
vertex) and differ from the coin of $s$ and the two conditioning phases.
\end{proof}

Since $\alpha$ and $\beta$ are uniform and independent (they are shifts of $\theta_s$ and of
$\theta_{\mathrm{next}(s)}$, and $\mathrm{next}(s)\ne s$), the probability of a bad candidate is
\begin{equation}\label{eq:p}
\Pr(A_{s,t})=\frac12\cdot\frac19\sum_{\alpha,\beta\in\Z}\ \sum_{h}\ \prod_{i<w}\nu(h_i)\,
\bigl[(\beta,\beta+1)\notin S_w(\alpha,h)\bigr]=\frac{M_w}{18\cdot 6^{w}},
\end{equation}
where $\nu(\blank)=1/2$ and $\nu(c)=1/6$. The first factor is the coin, the second the two phases; $M_w$ is the number
of failing triples $(\alpha,\beta,h)$ weighted by $3$ for every blank. Running Lemma~\ref{lem:dp} forward over all
words at once, with each state carrying its integer weight, computes $M_w$ exactly with at most $512$ states per step.
For $w=84$,
\begin{multline*}
M_{84}=49\,523\,452\,486\,665\,134\,363\,607\,577\,722\,400\\
849\,617\,427\,959\,262\,916\,893\,229\,349\,750,
\end{multline*}
so every bad event has probability
\begin{equation}\label{eq:pval}
p=\frac{M_{84}}{18\cdot 6^{84}}\approx 1.18805\times10^{-5}.
\end{equation}
By the symmetry $x\mapsto x+1$ of the window problem, $M_{84}$ is three times the sum of the failure weights from
the start pair $(0,1)$ to the three targets $(0,1)$, $(1,2)$, $(2,0)$, which are $0$,
\begin{multline*}
F_1=7\,535\,114\,620\,180\,877\,916\,347\,227\,994\,865\\
682\,345\,462\,389\,290\,332\,794\,189\,453\,125
\end{multline*}
and
\begin{multline*}
F_2=8\,972\,702\,875\,374\,166\,871\,521\,964\,579\,267\\
934\,193\,680\,263\,797\,306\,170\,220\,330\,125 .
\end{multline*}

\section{Dependencies and the local lemma}\label{sec:lll}

The event $A_{s,t}$ is determined by the coin of $s$, the phases $\theta_s$ and $\theta_{\mathrm{next}(s)}$, and, for
each partner $v_i$, the coin deciding whether $v_i$ offers and the phase $\theta_{\iota(v_i)}$. Two events that share
none of these variables are independent, and an event is mutually independent of all events sharing no variable
with it.

\begin{lemma}[dependency count]\label{lem:count}
Each event $A_{s,t}$ shares a variable with at most $d=2(3w+5)+2B+w(B+w)$ other events; for $w=84$ and $B\le252$
this is at most $29242$.
\end{lemma}

\begin{proof}
Let $A_{s',t'}$ share a variable $x$ with $A_{s,t}$. If $x$ is one of the three variables read directly by
$A_{s',t'}$ (its own coin or the phases of $s'$ and $\mathrm{next}(s')$), then $s'$ lies in the set $Q$ of slots
consisting of $s$, $\mathrm{next}(s)$, the $w$ slots $\iota(v_i)$, the slots before each of these, and the $w$ slots
$\mathrm{slot}(v_i)$; so $|Q|\le 3w+5$ and these events number at most $2|Q|$. Otherwise $x$ is read through a
partner $v'$ of the window of $A_{s',t'}$, and that event is determined by $v'$ (its slot and side are those of
$m(v')$). Then $v'$ lies in the set $Z$ consisting of the blocks of $s$ and $\mathrm{next}(s)$ and, for each $i$, the
block of $\iota(v_i)$ and the other candidate window in the slot of $v_i$: if $x$ is a phase, $\iota(v')$ is one of
$s$, $\mathrm{next}(s)$, $\iota(v_i)$; if $x$ is the coin of a slot, $v'$ lies in a candidate of $s$ (inside the
blocks of $s$ and $\mathrm{next}(s)$) or of the slot of some $v_i$, and then either on the same side as $v_i$ (inside the
block of $\iota(v_i)$) or on the other side; if $x$ is a private coin, $v'=v_i$. Blocks have at most $B$ vertices and
candidates $w$, so $|Z|\le 2B+w(B+w)$.
\end{proof}

\begin{lemma}[Lov\'asz local lemma, symmetric form {\cite{EL,Spencer}}]
If each of finitely many events has probability at most $p$, each is mutually independent of all but at most $d$
others, and $e\,p\,(d+1)\le1$, then with positive probability none of them occurs.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $G$ have girth at least $w+B+1$, so that every cycle of $G-M$ has length at least $4w$
(Lemma~\ref{lem:far}(1)). For $B=252$ this is the first statement: girth $337$, with a perfect matching. For the
second, a cubic bipartite graph has a perfect matching \cite{Konig}, and every cycle of $G-M$ alternates between the
two sides and so has even length; by \eqref{eq:slotlen} we may take $B=251$, and girth $336=w+251+1$ suffices.
By \eqref{eq:pval} and Lemma~\ref{lem:count},
\[
e\,p\,(d+1)\le e\cdot\frac{M_{84}}{18\cdot6^{84}}\cdot 29243<0.9444<1,
\]
so with positive probability no candidate is bad, every selected window can be completed, and Lemma~\ref{lem:colour}
gives a domatic colouring.
\end{proof}

\begin{remark}
The margin is thin at $w=84$ and the same computation fails for $w=83$, where the analogue of the left side is about
$1.079$. The threshold $336$ is where this numerical test first passes; nothing here suggests it is the truth. An
earlier version of the method, with a single window per slot and a cruder bound on its failure probability, needed
girth $8850$.
\end{remark}

\section{Formalisation}\label{sec:lean}

The proof is formalised in Lean~4 with Mathlib, in the folder \texttt{lean/} of the release (namespace
\texttt{DomaticGirth336}). The main statements are \texttt{domatic\_three\_of\_girth\_337} (a finite cubic graph with
a perfect matching and girth at least $337$) and \texttt{domatic\_three\_of\_bipartite\_girth\_336} (a finite cubic
graph that is $2$-colourable, has a perfect matching and has girth at least $336$); both conclude that some
$\varphi\colon V\to\Z$ has every closed neighbourhood seeing every colour. K\H{o}nig's theorem is not formalised;
the perfect matching is a hypothesis of the bipartite statement. Table~\ref{tab:lean} maps the steps above to Lean.

\begin{table}[h]
\small
\begin{tabular}{@{}p{0.3\textwidth}>{\raggedright\arraybackslash}p{0.64\textwidth}@{}}
\toprule
Paper & Lean \\
\midrule
Lemma~\ref{lem:far} & \texttt{DomaticGirth.far\_of\_egirth} \\
Slots, \eqref{eq:slotlen}, halves, blocks & \texttt{Slots.lean}: \texttt{slots}, \texttt{slotLen\_bounds}, \texttt{bc\_range} \\
Lemma~\ref{lem:colour} & \texttt{Colouring.lean}: \texttt{isDomatic\_colour} \\
Offers and \eqref{eq:window} & \texttt{Events.lean}: \texttt{not\_inSel\_of\_offered}, \texttt{isDomatic\_of\_good} \\
Lemma~\ref{lem:dp} & \texttt{Window.lean}: \texttt{reachB}, \texttt{exists\_seq\_of\_testBit\_reachB} \\
Lemma~\ref{lem:sep} & \texttt{Slots.lean}: \texttt{slot\_mate\_win\_ne}, \texttt{phaseIdx\_mate\_win\_ne}, \texttt{mate\_win\_sep} \\
Lemma~\ref{lem:law} & \texttt{Measure.lean}: \texttt{measureReal\_offer}, \texttt{measureReal\_fibre} \\
\eqref{eq:p}, \eqref{eq:pval} & \texttt{Measure.lean}: \texttt{measureReal\_bad}, \texttt{measureReal\_bad\_eq}; \texttt{Window.lean}: \texttt{missTotal\_eq} \\
Lemma~\ref{lem:count} & \texttt{Count.lean}: \texttt{determined\_bad}, \texttt{card\_nbhd}, \texttt{card\_nbhd\_le} \\
Local lemma & \texttt{UniformPi.exists\_avoid}, \texttt{lll\_numeric} \\
Theorem~\ref{thm:main} & \texttt{Main.lean}: \texttt{domatic\_three\_of\_girth\_337}, \texttt{\dots\_bipartite\_girth\_336} \\
\bottomrule
\end{tabular}
\caption{Where each step is proved in Lean.}\label{tab:lean}
\end{table}

Lean proves \eqref{eq:p} as an identity: the probability of a bad candidate is computed as a sum over fibres of the
variables the event reads, with the fibre measures obtained from the independence of the uniform product measure.
The value of $M_{84}$ is then checked by the Lean kernel (\texttt{decide +kernel}) running the transfer of
Lemma~\ref{lem:dp} on $9$-bit masks; this is the computer-assisted step of the proof and takes a few minutes. The
local lemma is the symmetric form for events determined by blocks of independent coordinates, taken from a vendored
formalisation of the variable version. The main theorems use only the axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. Fifteen mutants, each a stronger false variant of a statement
(girth $336$ for general graphs, girth $335$ for bipartite graphs, $3$-colourable in place of bipartite, $B=253$,
the constant $M_{84}$ minus one, a dependency bound of $31000$, a uniform offer law, and others), are all rejected.
Independently of Lean, an exact rational implementation of the computation reproduces the three weights from the
start pair $(0,1)$ and agrees with brute force for $w\le5$.

\section*{Acknowledgements and AI use}
The author used AI tools in this work. The two-window construction, the exact failure computation and the girth
bound $336$ were found by Codex (OpenAI, model gpt-6.3-astra), improving an earlier one-window version at girth
$8850$ found and formalised by Claude Opus~5.5 (Anthropic). Claude checked the construction independently, wrote the
Lean formalisation of the result and this paper. The author is responsible for its content.

\end{document}